\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=.96in,right=.96in,top=.85in,bottom=.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,microtype}
\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{205275}
\usepackage[colorlinks=true,allcolors=linkink,pdfauthor={Alexander Whatley},pdftitle={Straight lines and pseudolines at levels four through twelve}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}\newtheorem{computation}[theorem]{Finite calculation}
\newcommand{\lin}{\mathrm{lin}}\newcommand{\ps}{\mathrm{ps}}
\newcommand{\fL}{F_k^{\lin}}\newcommand{\fP}{F_k^{\ps}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\allowdisplaybreaks[1]
\title{\bfseries Straight lines and pseudolines\\at levels four through twelve}
\author{Alexander Whatley}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare the maximum number of exchanges at a fixed level in arrangements of straight lines and pseudolines. For every number of sites, straight lines attain the pseudoline maximum at each of the levels four through nine. The limiting numbers of exchanges per site first separate at level ten, where the straight and pseudoline values are \(307/97\) and \(111/35\), respectively. We also prove strict separations at levels eleven and twelve. At level twelve, every sufficiently long run of zero cost in the sharp pseudoline bound forces an impossible order of 35 chord slopes on fourteen sites. We prove this slope obstruction over the reals and use an integer graph potential to turn it into a positive density loss. The same limiting densities govern the full-direction planar \(k\)-set problem. We conjecture that the straight density is strictly smaller at every fixed level \(k\ge 10\).
\end{abstract}

\section{The two extremal problems}\label{sec:intro}
Take \(n\) points \(P_i=(x_i,y_i)\) in the plane, numbered so that \(x_1<\cdots<x_n\). As \(t\) increases from \(-\infty\) to \(+\infty\), the functions
\[
                        f_i(t)=y_i-tx_i
\]
change order. Count a crossing when it changes the \emph{set} of the lowest \(k\) functions. Equivalently, count the chords \(P_aP_b\) with exactly \(k-1\) sites strictly below their supporting line. We take generic configurations, so exchanges occur one at a time. Write \(\fL(n)\) for the maximum of this count. A finite collection of strict chord-side inequalities persists under a sufficiently small generic perturbation.

For the pseudoline version, start with the permutation \(1,\ldots,n\), end with \(n,\ldots,1\), and exchange adjacent entries until every pair has crossed exactly once. The maximum possible number of exchanges in positions \(k,k+1\) is \(\fP(n)\), the maximum multiplicity of \(s_k\) in a reduced word for reversal. An ordinary line sweep gives such a word. We put \(F_k^X(k)=0\) in both models \(X\in\{\lin,\ps\}\). Our main quantities are the limits \(c_k^X=\lim_{n\to\infty} F_k^X(n)/n\) with \(k\) fixed.

Gaetz, Gao, Jiradilok, Nenashev and Postnikov established the rationality and repeatable-pattern description of the pseudoline density, determined the first three pseudoline levels, and related it to generalized \(k\)-sets~\cite{gg}.

\begin{theorem}\label{th:main}
For every \(4\le k\le9\) and every \(n\ge k\), \(F_k^{\lin}(n)=F_k^{\ps}(n)\). The densities in both models are given or bounded by Table~\ref{tab:main}. In particular \(c_k^{\lin}<c_k^{\ps}\) for \(k=10,11,12\).
\end{theorem}
\begin{table}[ht]
\centering
\begin{tabular}{c c c c}
\toprule
Level \(k\)& Straight density & Pseudoline density & Certified density loss\\
\midrule
4&\(21/10\)&\(21/10\)&\(0\)\\
5&\(7/3\)&\(7/3\)&\(0\)\\
6&\(53/21\)&\(53/21\)&\(0\)\\
7&\(19/7\)&\(19/7\)&\(0\)\\
8&\(43/15\)&\(43/15\)&\(0\)\\
9&\(160/53\)&\(160/53\)&\(0\)\\
\addlinespace
10&\(307/97\)&\(111/35\)&\(22/3395\)\\
11&\([36/11,\,56/17]\)&\(89/27\)&\(\ge 1/459\)\\
12&\([58/17,\,140/41-1/396868561]\)&\(140/41\)&\(\ge 1/396868561\)\\
\bottomrule
\end{tabular}
\caption{The loss is the pseudoline density minus the straight density. An interval gives proved bounds on the straight optimum.}\label{tab:main}
\end{table}
There is a second, classical counting convention. Write \(K_k^{\lin}(n)\) for the maximum number of distinct \(k\)-element subsets strictly separable from their complement by an affine line, with all directions allowed. A full turn of the normal sees these sets. For \(1\le k\le n/2\), Dey proved the general upper bound \(O(nk^{1/3})\)~\cite{dey}. The generalized count \(K_k^{\ps}(n)\) counts the distinct subsets in the first or last \(k\) positions at any time along one reversing wiring diagram. Proposition~\ref{prop:circle} explains why these counts have the same limiting densities as their respective one-sided problems.

At 35 sites the two full-direction ten-set maxima differ by one~\cite{ten}. A difference at one size leaves open whether there is a positive loss per site as \(n\) grows. Theorem~\ref{th:main} establishes such a loss at three consecutive fixed ranks.

\begin{conjecture}\label{con:all}
For every fixed integer \(k\ge10\), there exists \(\delta_k>0\) such that \(c_k^{\ps}-c_k^{\lin}=\delta_k\).
\end{conjecture}
Thus the predicted difference is \(\delta_k n+o(n)\) in each counting convention. The conjecture imposes no uniform lower bound on \(\delta_k\) as \(k\) varies. Rank thirteen is the first unsettled case. The exact straight densities at eleven and twelve are also open.

\begin{proposition}\label{prop:circle}
For each fixed \(k\) and \(X\in\{\lin,\ps\}\), the two maxima satisfy
\[
                  \lim_{n\to\infty}\frac{K_k^X(n)}{n}
                  =\lim_{n\to\infty}\frac{F_k^X(n)}{n}=c_k^X .
\]
\end{proposition}
\begin{proof}
Existence of the pseudoline limit follows from~\cite{gg}. For straight lines, take two finite drawings, each with at least \(k\) sites. Around each of the two points \((X,X^2)\), \(X=0,1\), place its drawing by the map
\[
           (x,y)\longmapsto (X+\epsilon x,\ X^2+2X\epsilon x+\epsilon^2y).
\]
Its internal crossing times are \(2X+\epsilon s\), with \(s\) the original crossing times. For small \(\epsilon>0\) the whole cluster lies below the other at those times. Thus the combined drawing retains all the counted exchanges in both drawings. This gives superadditivity for sizes at least \(k\). For a fixed block size \(m\ge k\), write \(n=qm+r\) with \(k\le r<k+m\). Dividing by \(n\) and passing to the lower limit gives at least \(F_k^{\lin}(m)/m\). Taking the supremum over \(m\) proves existence, since the pseudoline bound is linear for fixed \(k\).

In a half-turn the sum of the labels in the bottom set increases strictly at each exchange, so the sets it visits are distinct. Hence \(K_k^X(n)\ge F_k^X(n)\) for \(n>k\). For the converse, let \(a,b\) count the labels visiting the first and the last \(k\) positions, respectively, in the same half-turn. For \(n>2k\), a label \(i\) that first visits the first \(k\) and subsequently the last \(k\) must have \(i\le2k-1\). At the first visit at least \(i-k\) smaller labels are behind it, and those pairs have already crossed. The last visit leaves room behind it for at most \(k-1\). Reversing the initial order gives \(i\ge n-2k+2\) in the other visit order. Hence \(a+b\le n+4k-2\). Restrict the arrangement to the visiting labels on each side in turn. All its exchanges on that side persist, and the last positions can be counted as first positions by reversing the orientation. It follows that
\[
             K_k^X(n)\le F_k^X(a)+F_k^X(b)+2.
\]
For each \(\epsilon>0\), convergence gives \(F_k^X(s)\le(c_k^X+\epsilon)s+C_{k,\epsilon}\) at every size \(s\ge k\). Divide by \(n\) and let \(\epsilon\) decrease to zero. This gives the claim, including the straight case.
\end{proof}

\section{An exact transfer that retains the chord endpoints}\label{sec:transfer}
The usefulness of a reduced wiring diagram here is that its \(k\)-subsets can be specified without specifying the other levels. Let \(A(t)\) be its bottom set between exchanges. Each exchange replaces a label \(a\) by \(b>a\). At any two nonevent times \(s<t\),
\begin{equation}
  a<b\quad\text{for all } a\in A(s)\setminus A(t),\
                              b\in A(t)\setminus A(s). \label{eq:ws}
\end{equation}
Conversely, a sequence of such exchanges satisfying \eqref{eq:ws} from the first \(k\)-subset to the last is the level of a reduced wiring diagram~\cite[Proposition 2.3]{gg}. The following construction reads sites in their horizontal order. Its edges retain the information needed to recover the endpoints and the order of local chords.

After processing \(1,\ldots,j\), write \(L(t)=A(t)\cap[j]\). An exchange from a processed to an unprocessed site is \emph{pending}. At each pending exchange \(|L|\) drops by one. There are exactly
\[
              m=\min(j,k)-\max(0,j-n+k)
\]
such exchanges. Their chronological order cuts the time axis into gaps \(I_0,\ldots,I_m\). Define \(G_{ab}\), \(0\le a\le b\le m\), to be one if there are times \(s<t\) in gaps \(I_a,I_b\) for which \(L(t)\setminus L(s)\ne\varnothing\). In particular \(G_{aa}=0\) says that the left set is constant on \(I_a\).

When the next site \(v=j+1\) is added, track its membership \(w(t)\in\{0,1\}\). Initially \(w=\ind_{v\le k}\), and finally \(w=\ind_{v>n-k}\). Choose which old pending exchanges end at \(v\) (an entry \(0\to1\)) and which old gaps receive a new departure from \(v\) (an exit \(1\to0\)). These two indexed subsets are called the ending and starting masks. A departure can only split a gap with \(G_{aa}=0\). Indeed an internal exchange in the same gap would give a later-only old site and an earlier-only \(v\), violating \eqref{eq:ws}.

Split the chosen gaps into cells and keep the old gaps otherwise. Write \(i(C)\) for the old gap index of a cell and \(w(C)\) for its status. Reject a choice if two ordered cells \(C\preceq D\) have \(w(C)=1,\ w(D)=0,\ G_{i(C)i(D)}=1\). Among all other choices, remove boundaries at completed exchanges and keep those at new or continuing pending exchanges. For each new pair of gaps, its gain bit is the logical OR over ordered constituent cells of
\[
                G_{i(C)i(D)}\ \lor\ \bigl(w(C)=0\ \land\ w(D)=1\bigr).
\]
The reward \(r\) is the number of old slots ending at \(v\).

\begin{lemma}\label{lem:transfer}
Starting at the empty history, the transfer generates precisely the admissible complete level paths. Their scores equal their numbers of exchanges.
\end{lemma}
\begin{proof}
A split gap has constant old set, so the gain test on the fine cells is exact. The only new violation of \eqref{eq:ws} would pair the new, largest label when earlier-only with an old, later-only label. This is precisely the rejection test. In the converse direction retain an ordered list of pending records, each with its originating site. A chosen ending fills that record's second endpoint. A new departure is inserted in a gap with no older events. This produces a representative of every accepted successor with the stated gain matrix. Induction processes all labels. At the last cut no event is pending, and each completed exchange has been counted once. Apply the correspondence preceding \eqref{eq:ws}.
\end{proof}

\paragraph{The asymptotic calculation.}
The \(n-2k\) interior steps for \(n\ge2k\) have the same transition rule with initial and final status both zero. The two end segments have lengths \(k\), hence bounded reward for fixed \(k\). If integers \(p,q>0\) and an integer function \(H\) on the finite interior graph satisfy
\begin{equation}
            \sigma(u,v)=H(u)-H(v)+p-qr(u,v)\ \ge0,             \label{eq:slack}
\end{equation}
then any interior walk of length \(\ell\) has reward at most \(p\ell/q+O_k(1)\), by summation. A repeatable admissible period gives a lower bound by repeating it between finite ends. In the implementations the first gain row may be omitted after initialization. The new label starts inactive on the first gap, which cannot split, and that gap transfers only to the next first gap. Thus the omitted bits affect neither rejection nor the other successor rows. Equivalently one may fill this row throughout. The all-zero projected interior state is feasible by taking the first \(k\) departures with no internal exchanges. Every history at another state can be replayed from this state because fewer gain bits only weaken the rejection test and preserve bitwise inclusion at the successor. A partial interior history can be terminated by supplying the \(k\) last sites as endpoints, one for each pending slot in chronological order. Each final site then enters once and stays. This respects \eqref{eq:ws}. These observations justify both the interior upper certificates and the cyclic lower constructions.

The rank-twelve computation uses a further exact quotient. Each gain bit imposes an implication on the status of a new site for ordered cells. Write \(L_i,R_i\) for the status at the start and end of old gap \(i\). Then \(R_i\Rightarrow L_i\), \(R_i\Rightarrow L_{i+1}\) at the next boundary, and \(G_{ij}=1\) imposes \(L_i\Rightarrow R_j\). Close under composition and adjoin each implied \(L_i\Rightarrow R_j\) with \(i\le j\). Adding the resulting implied bits leaves the legal masks unchanged. For the successor update, route a composition through a common cell in an unsplit gap, or through the last and first cells on either side of the common boundary. Those cells merge or stay adjacent. Thus closing under these implications before a step or after it gives the same normalized successor. Every zero-cost action used below is retained with both physical masks. The verification archive specifies the closure and its bit representation.

\paragraph{The finite calculation.}
Keep both boundary segments and assign the terminal score to each state. An interior suffix of length \(\ell\) has value
\[
                 V_{\ell+1}(u)=\max_{u\to v}\bigl(r(u,v)+V_\ell(v)\bigr).
\]
Two complete value vectors differing by a constant after \(d\) steps continue to differ by that constant after every further step. Checking all their entries proves eventual periodicity. The initial boundary evaluated against each suffix gives the exact finite maximum. At small sizes where the end segments overlap one uses the prescribed initial and final statuses directly, or the symmetry \(F_k^X(n)=F_{n-k}^X(n)\) for \(k<n\).

\section{Attainment through level nine}\label{sec:attain}
\begin{computation}\label{comp:upper}
For \(4\le k\le11\) the projected transfer satisfies \eqref{eq:slack} with \(p/q\) equal to the pseudoline entry of Table~\ref{tab:main}. For \(4\le k\le9\), evaluation with both finite ends gives the formulas in Appendix~\ref{app:finite}.
\end{computation}
\noindent
Table~\ref{tab:scalar} specifies the finite checks of the density upper bounds. For each row, begin with the zero projected state, generate every pair of legal masks recursively in their chronological order, and test \eqref{eq:slack} against the stored integer potential. Distinct actions with the same endpoints are counted separately in this table.
\begin{table}[ht]
\centering\small
\begin{tabular}{r r r r r}
\toprule
\(k\)&Projected states&Labeled actions&\(\max H\)&Straight period (exchanges/sites)\\
\midrule
4&23&273&20&\(21/10\)\\
5&103&1,928&8&\(42/18\)\\
6&515&14,695&84&\(53/21\)\\
7&2,799&118,723&32&\(19/7\)\\
8&16,242&1,004,530&90&\(43/15\)\\
9&99,355&8,824,945&362&\(160/53\)\\
10&634,710&79,983,430&261&\(307/97\)\\
11&4,204,379&744,209,771&237&\(36/11\)\\
\bottomrule
\end{tabular}
\caption{Projected interior graphs and straight periodic lower constructions. Every stored potential has been translated to have minimum zero.}\label{tab:scalar}
\end{table}

For the finite upper calculation at levels \(4,\ldots,9\), the terminal values are computed from the full gain matrix, keeping the last column as terminal sites enter. An independent recurrence checks the formula at every \(k\le n\le225+d_k\) and compares the complete vectors at total sizes \(225\) and \(225+d_k\). Their differences in every coordinate are \(g_k\), where
\[
 (d_k,g_k)=(10,21),(18,42),(21,53),(7,19),(15,43),(53,160)
\]
in increasing order of \(k\). The recurrence in Section~\ref{sec:transfer} extends the upper calculation to all sizes. This check compares vectors of integers, including all 99,355 entries at level nine.

\paragraph{Straight periodic drawings.}
Choose \(p\) increasing abscissae \(X_0,\ldots,X_{p-1}<X_0+D\) and offsets \(B_0,\ldots,B_{p-1}\). Put \(x_{r+hp}=X_r+hD\) and \(y_{r+hp}=x_{r+hp}^2+B_r\) for every \(h\in\mathbb Z\). Shifting an index by \(p\) applies the same affine transformation to every point. For a proposed chord with endpoints \((u,v),(s,t)\) set \(w=s-u>0\) and \(h=t-v\). At a site of phase \(X,B\) and translate \(j\) its signed height, multiplied by \(w\), is
\begin{equation}
 wD^2j^2+(2wDX-hD)j+w(X^2+B-v)-h(X-u).                     \label{eq:quad}
\end{equation}
The discriminant and integer square roots count \emph{every} negative value at integral \(j\), and the zero test identifies the two endpoints. Exactly \(k-1\) negative values, summed over the phases, certify a counted chord. Cropping to \(n\) sites loses only the bounded number of marked translates near the ends. All sites below any one of the finitely many marked representatives lie at bounded distance from it, by \eqref{eq:quad}.

For example, at level four take \(x_i=i,\ y_i=6i^2+b_{i\bmod10}\) with
\[
          b=(21,-84,-37,0,12,-16,12,31,13,-6).
\]
For left endpoints in residues \(0,\ldots,9\), the following displacements give chords with exactly three sites below them.
\[
\begin{array}{c|cccccccccc}
 i\bmod 10&0&1&2&3&4&5&6&7&8&9\\ \hline
 j-i&2,3,4&1&1,2&1,4&1,2,3&1&1,2&1,2,3&1,2&1,2
\end{array}
\]
There are 21 marked chords per ten sites. Multiplying both coordinates by 6 puts this example into the form of \eqref{eq:quad}. The same integer test gives the other straight periods in Table~\ref{tab:scalar} and the period \(58/17\) at level twelve. For context, straight witnesses for the known pseudoline densities \(1,3/2,11/6\) in the first three ranks are obtained from \(y_i=i^2\), \(y_i=i^2+2(i\bmod2)\), and \(y_i=25i^2+B_{i\bmod6}\) with \(B=(48,111,57,-39,62,-43)\), respectively. The corresponding upper bounds follow from~\cite{gg}.

\paragraph{Straight drawings at every finite size.}
A periodic interior alone loses a bounded number of chords at its ends. To recover the exact finite maximum, give each residue class finite left and right point lists and repeat the certified middle between them. A template uses \(y=Cx^2+B\) with \(C>0\). Moving a right-hand point horizontally by \(h\) along its period changes its height above a stationary line of slope \(s\) by
\[
                         h(2Cx-s)+Ch^2 .
\]
The determinant tests at the cut check that the marked chord, its endpoints, and its required lower sites stay together. Points sent farther away stay strictly above it, using this quadratic bound, or its reflection at the other cut. The inserted middle contributes the prescribed number of new chords. Checking the base configuration, all cut conditions and all shifts in one period therefore proves the lower bound for every repetition. The remaining finite sizes are covered by individual integer coordinates or checked truncations. At level nine, for example, 53 residue classes use a 53-site period, the largest induction base has 441 sites, and the last exception to the eventual floor formula is \(n=176\). The coordinate checks at all six ranks equal the upper values in Appendix~\ref{app:finite}. This proves the finite assertion of Theorem~\ref{th:main} and its first six density entries. At level four one can also determine the full-turn count.
\[
       K_4^{\lin}(n)=K_4^{\ps}(n)=\fl{21n/10}\qquad(n\ge11).
\]
Indeed the circular lift of~\cite[Lemma 2]{ten} gives the upper bound by summing \eqref{eq:slack} over one turn. The matching coordinates use a periodic sequence of angular gaps with a finite change in each residue class. The certificate checks all marked oriented chords at finite sizes and bounds the determinant error in wrapping the parabolic period onto a circle for the entire tail.

\section{The separations at levels ten and eleven}\label{sec:ringel}
At these ranks the endpoint information of Lemma~\ref{lem:transfer} detects local patterns that no straight drawing can contain. To see how this changes a density, fix a finite list of forbidden action words and add a variable to the transfer state. This variable records the longest suffix of past actions that is a proper prefix of a listed word. Discard an action that completes any word and update the suffix on every other action. A straight sweep gives a path in this product whenever each word has a geometric contradiction independent of the exterior sites. An integer potential on the product now gives a straight upper bound by \eqref{eq:slack}.

\begin{computation}\label{comp:1011}
Two words of length eleven at level ten give a straight upper bound \(307/97\). Two words of length seventeen at level eleven give a straight upper bound \(56/17\). The corresponding unrestricted pseudoline periods are \(111\) exchanges on \(35\) sites and \(89\) on \(27\) sites.
\end{computation}
\noindent
To verify a short word, mark an old pending event as having an unknown left endpoint. Fill or start each event in the prescribed chronological slot while reading the word. Wholly local chords and the active local sites at these chords are then determined. If \(p<q\), active sites other than the exchanging endpoints lie below the line \(P_pP_q\) at its exchange. These statements specify signs of ordered triangle brackets \([abc]=\det(P_b-P_a,P_c-P_a)\).

At level ten take local labels \(0,2,3,4,5,6,10\) from the first word. Seven marked chords determine the signs needed on these seven sites. An eighth site lies to the right of the entire word. At the final cut of the word, gap \(r\) contains exactly \(r\) active future sites. In a gap containing a wholly local chord their set is fixed. Otherwise there would also be a wholly future exchange. Comparing times before and after both exchanges would give an earlier-only future site and a later-only processed site, contrary to \eqref{eq:ws}. The six chords requiring absence of the future site are in gaps 0 and 2. Gap 0 uses no future sites and gap 2 uses two. The chord requiring presence is in gap 5 and uses five. Hence at least three candidates have the required signs. Reflection gives the second forbidden word. At level eleven each word determines the requisite signs directly on nine actual sites. The geometric certificate for either word uses nine local chords.

For \(a<b<c<d\), the second divided differences on \(abc,abd,acd,bcd\), in that order, form a monotone sequence. Each consecutive difference is a positive abscissa gap times the same third divided difference. Their signs can therefore change at most once. The sign of the second divided difference is the sign of the ordered bracket. Propagating this rule forces the triangle signs on the eight ordinary points at level ten and on the nine selected points at level eleven. In the former case append the vertical point at infinity, for which \([ab\infty]\) has fixed sign when \(a<b\).

Finally, for each selected ordered quintuple the identity
\[
                  [abc][ade]-[abd][ace]+[abe][acd]=0
\]
forces the term with the distinct sign to have magnitude larger than either other one. The supplied eighteen comparisons in each certificate, taken with their specified positive integer multiplicities, give identical products on the two sides of a strict inequality. This is a final-polynomial obstruction in the sense of Bokowski and Richter~\cite{br}. Its verification consists of bracket signs and cancellation of integer exponent vectors. Appendix~\ref{app:words} specifies the words, and the companion certificate supplies the individual quintuples and multiplicities.

The rank-ten potential tests all \(80{,}039{,}421\) permitted labeled actions of the \(634{,}988\)-state product. The rank-eleven potential tests \(463{,}326{,}747\) weighted inequalities on \(4{,}213{,}964\) product states. Here parallel actions with the same destination and matching state retain their largest reward, which is sufficient for an upper bound. A mask replay in the unrestricted graphs verifies the two stated pseudoline periods. Together with the straight constructions in Table~\ref{tab:scalar}, these checks give
\[
 c_{10}^{\ps}-c_{10}^{\lin}
 =\frac{111}{35}-\frac{307}{97}=\frac{22}{3395},\qquad
 c_{11}^{\ps}-c_{11}^{\lin}\ \ge\ \frac{89}{27}-\frac{56}{17}=\frac1{459}.
\]

\paragraph{Finite consequences.}
At level ten the first one-sided separation is \(F_{10}^{\lin}(85)=248<249=F_{10}^{\ps}(85)\). The two maxima agree again at \(86,87,88\). At level eleven, \(F_{11}^{\lin}(92)=279<280=F_{11}^{\ps}(92)\). These follow by the product recurrence with both finite boundaries and integer drawings attaining the straight upper counts. For comparison, the earlier counts \(110\) and \(111\) on 35 sites concern a full turn~\cite{ten}. The straight one-sided value at level ten also has the eventual formula
\begin{align*}
 F_{10}^{\lin}(n)&=\fl{307n/97}-20+\ind_{\{n\bmod97\in R\}}\qquad(n\ge857),\\
 R&=\{5,6,12,18,30,35,42,48,60,72,90\}.
\end{align*}
The filtered suffix vectors at total sizes 233 and 330 differ by 307 throughout. For the matching straight lower bounds, finite ends accept blocks with \((97,307),(164,519),(152,481)\) sites and exchanges, respectively. Their normalized costs \(307\,(\text{sites})-97\,(\text{exchanges})\) are \(0,5,7\). Additional certified ends and short blocks reduce the finite coverage to the stated threshold. The supplement contains the residue arithmetic and the exceptional finite drawings.

\section{A forbidden slope order at level twelve}\label{sec:twelve}
At level twelve it suffices to exclude long runs of zero cost. A critical component means a strongly connected component of the zero-cost graph containing a directed cycle. Write \(s_{pq}\) for the slope of \(P_pP_q\) when \(p<q\). In the next displays \(pq\) stands for \(s_{pq}\), and rows are read consecutively from left to right.

\begin{lemma}\label{lem:35}
Fourteen points \(a,\ldots,n\) with strictly increasing abscissae cannot have their slopes strictly increasing in the order displayed below.
\begin{equation}
\begin{array}{*{12}l}
bc&ef&eg&gh&fh&df&bd&cf&ac&ad&dg&gj\\
cg&be&ab&kl&ek&de&cd&em&mn&kn&gk&fg\\
gm&km&jl&ln&il&hi&ij&jm&ik&jk&lm
\end{array}                                                     \label{eq:35}
\end{equation}
\end{lemma}
\begin{proof}
Give line \(pq\) the homogeneous vector \((x_p,y_p,1)\times(x_q,y_q,1)\) and write \(D(E,F,G)\) for the determinant of the three line vectors as rows. Deleting \(h,i\) from \eqref{eq:35} leaves an order on 29 slopes of twelve sites, displayed in Appendix~\ref{app:12}. That appendix proves that its order forces \(D(eg,df,jm)<0\).

The two deleted sites force the opposite sign. Indeed \(hi<ij<jm\) and \(x_h<x_i<x_j\) give \(hj<jm\) by weighted averaging. Hence \(h\) lies above \(jm\). It lies above \(eg\) since \(eg<gh\), and below \(df\) since \(fh<df\). The slopes satisfy \(eg<df<jm\). At \(x_h\) the middle line is above both others, so \(eg\cap df\) lies to the left of \(df\cap jm\). Shearing the middle line horizontal, or expanding the three line vectors, gives \(D(eg,df,jm)>0\). This contradiction proves the lemma.
\end{proof}
\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(267,62)(0,27)
\put(42,73){\line(3,-1){150}}
\put(43,55){\line(1,0){194}}
\put(121,17){\line(2,1){130}}
\put(28,72){\makebox(0,0){\(eg\)}}
\put(245,55){\makebox(0,0){\(df\)}}
\put(256,83){\makebox(0,0){\(jm\)}}
\put(96,55){\circle*{3}}\put(197,55){\circle*{3}}
\put(148,48){\circle*{3.4}}\put(153,43){\makebox(0,0){\(h\)}}
\end{picture}
\caption{The side conditions at \(h\) force the intersection of \(eg\) and \(df\) to the left of the intersection of \(df\) and \(jm\). The twelve remaining sites force the reverse order.}\label{fig:h}
\end{figure}

\begin{computation}\label{comp:12}
The implication quotient at level twelve has \(N=9{,}679{,}697\) states. It admits an integer potential with \(p=140,q=41\) in \eqref{eq:slack}, checked on \(1{,}922{,}222{,}022\) distinct weighted transitions. There are two critical components. Each has 47 states, 53 labeled internal zero-cost actions, and a phase in \(\mathbb Z/41\mathbb Z\) that advances by one at each such action. From phase 14 in one component, every internal nineteen-step walk induces \eqref{eq:35} on local site positions
\[
                  0,1,2,3,5,6,7,9,12,13,14,15,16,18.
\]
From phase 25 in the other component the walks induce the reflected order.
\end{computation}
\noindent
For the graph check, visit the gain matrices from the empty projected state, impose the closure of Section~\ref{sec:transfer}, and apply \eqref{eq:slack} to each destination with its greatest reward. A second verifier generates the quotient directly in breadth-first order. It checks the potential on all \(3{,}284{,}270{,}669\) labeled actions and recovers the same 106 cyclic zero-cost actions. To find these actions, compute the strongly connected components on the zero-cost edges and retain \emph{all} labeled actions of zero cost inside them. Propagate a phase from a root in each component, testing the increment also on every return edge. Enumerate the nineteen-step walks from the indicated phases. Filling the pending event records recovers \eqref{eq:35} after restriction to the fourteen positions. Reflection reverses the chronology and sends position \(p\) to \(18-p\). The planar map \((x,y)\mapsto(-x,y)\) preserves realizability under this reversal. For the lower bound, a repeatable pseudoline period has 140 exchanges on 41 sites.

\begin{proof}[Proof of the level-twelve bound in Theorem~\ref{th:main}]
In any run of 59 internal zero-cost steps in either critical component, the appropriate phase occurs after at most 40 steps. At least nineteen steps remain. Computation~\ref{comp:12} and Lemma~\ref{lem:35} therefore limit a straight run to 58 internal steps there. Contracting the strongly connected components gives an acyclic graph. During a zero-cost run, each of the \(N-94\) other vertices can occur at most once, and each critical component can contribute at most 59 vertex occurrences. The entire run has at most \(N+24\) vertex occurrences.

A straight interior walk of length \(\ell\) and total cost \(d\) has at most \(d\) positive-cost edges, since the costs are integers. Its zero-cost pieces, counting isolated vertices as pieces, give
\[
                      \ell+1\le(d+1)(N+24).
\]
If its reward is \(R\), summing \eqref{eq:slack} gives \(41R=140\ell+H(\mathrm{start})-H(\mathrm{end})-d\). Divide by \(41\ell\), let \(\ell\) increase, and add the bounded contribution of the end segments. This yields
\[
      c_{12}^{\lin}\le\frac{140}{41}-\frac{1}{41(N+24)}
                     =\frac{140}{41}-\frac{1}{396868561}.
\]
The repeatable pseudoline period gives equality in its unrestricted upper bound. The 17-site straight period with 58 certified chords gives the other endpoint of the interval in Table~\ref{tab:main}.
\end{proof}

\paragraph{A full-direction comparison.}
At 51 sites the integer pseudoline upper bound is \(\lfloor140\cdot51/41\rfloor=174\), and a drawing of 51 integer points attains it. An entire progression gives different finite maxima.
\[
 K_{12}^{\lin}(109+41m)\le371+140m<372+140m=K_{12}^{\ps}(109+41m)
 \qquad(m\ge0).
\]
By the circular lifting lemma~\cite[Lemma 2]{ten}, for \(n\ge3k-1\) the changing sets have a weakly separated lift of shift \(n\) and reward \(K\). Its gain matrix repeats after \(n\) labels in the transfer of Section~\ref{sec:transfer}. Applying \eqref{eq:slack} on this closed walk bounds \(K\) by \(\lfloor140n/41\rfloor\). In the straight case one obtains the periodic path by choosing a center of depth at least \(k\), which exists for \(n\ge3k-1\). Around that center the active sites lie in an open semicircle, which orders their lifts. A leaving site precedes an entering one and the lifted sets are weakly separated across turns. The two periods used below have bounded span and compatible end sets. The supplement verifies the separation conditions for wrapping their concatenations into full-direction wirings. Thus a straight extremizer reaching the unrestricted integer upper bound would give a closed walk with cost \(140n-41K=8\). Off the two critical components an integer potential bounds the length of such a walk by \(18\cdot8=144\). For \(m\ge1\), enumerating all returning excursions of cost at most eight at the critical components forces one of 29 geometrically excluded words. At \(n=109\) a separate enumeration excludes every attaining straight walk. For the geometric exclusions one may choose the center at depth at least 20 for \(n\ge109\). Every block of at most twenty consecutive angular sites then lies in a single affine chart, so the local signs hold also across the cut of the circular order. Compatible pseudoline periods with parameters \((109,372)\) and \((41,140)\) provide the lower count on the whole progression. The supplement gives the excursion, bracket and wrapping certificates. This proves a loss of at least one on the progression. The zero-cost argument above proves the stronger asymptotic loss, which grows linearly with \(n\).

\section{The higher-rank question}\label{sec:end}
Conjecture~\ref{con:all} makes a separate assertion at every fixed rank. Reflecting a finite wiring gives \(F_k^X(n)=F_{n-k}^X(n)\), but then the reflected rank varies with \(n\). This symmetry alone cannot propagate a density gap from one fixed rank to the next.

The level-twelve proof suggests a sufficient criterion at a new rank. Suppose an integer potential certifies the pseudoline optimum \(p/q\). If, in every cyclic zero-cost component, the length of a straight internal run is bounded, the condensation graph bounds the length of every straight zero-cost run by some \(L\). A positive integer cost then occurs at least once in every contiguous block of \(L+1\) edges. Telescoping yields \(c_k^{\lin}\le p/q-1/[q(L+1)]\). This criterion requires control of paths that mix different maximizing cycles within a component. At level twelve the fourteen-site inequality supplies that control. A proof for all \(k\ge10\) would require a way to obtain such a loss at an arbitrary rank, or a different mechanism that passes a positive loss between fixed ranks.

\appendix
\section{Finite one-sided maxima at levels four through nine}\label{app:finite}
Write \(F_k(n)\) for the common value in Theorem~\ref{th:main} at these levels, and put \(F_k(k)=0\). With \(\ind_E\) the indicator of a condition \(E\), the first four formulas are
\begin{align*}
 F_4(n)&=\fl{21n/10}-6-\ind_{\{n\in\{8,12\}\}} &&(n\ge5),\\
 F_5(n)&=\fl{7n/3}-8-\ind_{\{3\mid n\ \text{or}\ n\equiv7\bmod18\}}
                           +\ind_{\{n=7\}}-2\ind_{\{n=10\}} &&(n\ge6),\\
 F_6(n)&=\fl{53n/21}-10-\ind_{\{n\in A\}}-2\ind_{\{n=12\}} &&(n\ge7),\\
 F_7(n)&=\fl{19n/7}-13+\ind_{\{n\in\{11,18,29\}\}}
                 -\ind_{\{n\in\{8,13,15,21\}\}}-3\ind_{\{n=14\}} &&(n\ge8),
\end{align*}
where \(A=\{7,8,13,14,18,23,25,46,67\}\). For the next two levels set
\[
 B_8(n)=\fl{43n/15}-15+\ind_{\{n\bmod15\in\{1,2,8,9,10\}\}},
 \qquad B_9(n)=\fl{(160n+39)/53}-18 .
\]
Subtract the correction in Table~\ref{tab:finite} from \(B_k(n)\). At every unlisted size the correction is zero.
\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}c c X@{}}
\toprule
\(k\)&Subtract&Sizes \(n\)\\\midrule
8&8&8\\
 &4&16\\
 &3&9\\
 &2&10, 15, 17\\
 &1&12, 14, 18, 22, 23, 24, 25, 31, 32, 39, 40, 47, 54, 55, 70\\\addlinespace
9&9&9\\
 &4&18\\
 &3&10, 19\\
 &2&17, 20\\
 &1&11, 12, 14, 15, 16, 21, 22, 23, 25, 26, 27, 28, 29, 30, 31, 34, 35, 36, 68, 69, 70, 71, 74, 122, 123, 124, 176\\
\bottomrule
\end{tabularx}
\caption{All corrections for the one-sided counts at ranks eight and nine, including \(n=k\).}\label{tab:finite}
\end{table}

\section{The forbidden words at levels ten and eleven}\label{app:words}
An action is written \(E/S\) in hexadecimal. Bit zero refers to the earliest old pending slot in \(E\) and to the first old gap in \(S\). Leading zeros are included to make the orders easy to compare. Each row group is read consecutively. The two signs in the left column simply distinguish the two words at that rank.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Level and word&Successive ending and starting masks\\\midrule
$10+$&\texttt{311/630}\quad \texttt{203/40a}\quad \texttt{0a9/4a8}\quad \texttt{283/606}\quad \texttt{069/454}\quad \texttt{019/412}\\
&\texttt{007/406}\quad \texttt{001/400}\quad \texttt{201/600}\quad \texttt{281/580}\quad \texttt{1a1/560}\\
\addlinespace
$10-$&\texttt{035/42c}\quad \texttt{00d/40a}\quad \texttt{003/402}\quad \texttt{001/400}\quad \texttt{301/700}\quad \texttt{241/4c0}\\
&\texttt{151/4b0}\quad \texttt{303/60a}\quad \texttt{0a9/4a8}\quad \texttt{281/602}\quad \texttt{063/446}\\
\addlinespace
$11+$&\texttt{503/c12}\quad \texttt{0b1/8b0}\quad \texttt{581/d04}\quad \texttt{067/84e}\quad \texttt{009/808}\quad \texttt{409/c04}\\
&\texttt{007/806}\quad \texttt{001/800}\quad \texttt{401/c00}\quad \texttt{541/b40}\quad \texttt{341/aa0}\quad \texttt{60b/c1a}\\
&\texttt{0c1/890}\quad \texttt{483/c0a}\quad \texttt{039/838}\quad \texttt{423/c06}\quad \texttt{009/804}\\
\addlinespace
$11-$&\texttt{201/900}\quad \texttt{603/c42}\quad \texttt{1c1/9c0}\quad \texttt{503/c12}\quad \texttt{091/830}\quad \texttt{583/d06}\\
&\texttt{055/82c}\quad \texttt{02d/82a}\quad \texttt{003/802}\quad \texttt{001/800}\quad \texttt{601/e00}\quad \texttt{203/902}\\
&\texttt{101/900}\quad \texttt{721/e60}\quad \texttt{20b/81a}\quad \texttt{0d1/8d0}\quad \texttt{483/c0a}\\
\addlinespace
\bottomrule\end{tabular}
\end{center}
For example, a slot in \(E\) closes an earlier event at the present site. A gap in \(S\) creates a record that starts at that site and has its other endpoint still unknown. This recovers the slope order and the sides of the selected sites used in Computation~\ref{comp:1011}.

\section{The twelve-site determinant inequality}\label{app:12}
Let the sites \(a,b,c,d,e,f,g,j,k,l,m,n\) have strictly increasing abscissae. With the convention of Section~\ref{sec:twelve}, assume their slopes increase along
\[
\begin{array}{*{10}l}
bc&ef&eg&df&bd&cf&ac&ad&dg&gj\\
cg&be&ab&kl&ek&de&cd&em&mn&kn\\
gk&fg&gm&km&jl&ln&jm&jk&lm
\end{array}\tag{C.1}
\]
We prove the strict determinant inequality
\[
                        D(eg,df,jm)<0. \tag{C.2}
\]
The proof uses only order and strict inequalities over the reals. It makes no restriction on the original horizontal spacings.
\subsection*{A necessary inequality on the left}
Write $[ijk]=\det(P_j-P_i,P_k-P_i)$. The seven sites through $g$ satisfy
\[
                              [dfg]+[deg]>0.                     \tag{C.3}
\]
Here and below a word comparison such as $cf<dg$ denotes $s_{cf}<s_{dg}$. Direction determinants and signed areas preserve their signs under the orientation-preserving affine maps used below. Under a homogeneous affine matrix $S$, each line vector transforms by $(\det S)S^{-T}$, so $D$ scales by $(\det S)^2$.

First put $Z=dg\cap be$. In the original coordinates $bd<dg<be$ implies $x_Z<x_b$. At $x_a$ the line $dg$ lies below $a$, and $cf,be$ lie above $a$, by $cf<ac$, $ad<dg$, and $be<ab$. Hence $x_a>x_Z$. Since $cf<dg$, the inequality $cf(x_a)>dg(x_a)$ implies that $Q_0=cf\cap dg$ lies to the right of $Z$. At $Q_0$ the line $be$ lies above $dg$, so $[beQ_0]<0$. Here the notation $E(x)$ means the height of the line $E$.

Use the affine coordinates $d=(0,0)$, $f=(1,0)$, $e=(0,1)$. They preserve orientation since $df<de$. Write $g=(p,q)$, $c=(C,-H)$ and $b=(-B,-I)$. The numbers $p,q,B,I,C,H$ are positive. Indeed $df<dg<de$ gives $q,p>0$. The inequalities $df<bd<de<cd$ give the signs of $[dfb],[deb],[dec],[dfc]$ as $-,+,-,-$, respectively. In these coordinates $bc<ef$ gives $B+I<H-C$. The direction inequality $cf<dg$ gives
\[
 S=q(1-C)-pH>0,\qquad Q_0=(-pH/S,-qH/S).
\]
Expanding $[beQ_0]<0$ now gives
\[
 \frac{B}{1+I}>\frac{pH}{S+qH}.
\]
Since $H-C>B/(1+I)$, these inequalities imply
\[
 0<(H-C)\{q(1-C)+(q-p)H\}-pH=(1+H-C)\{(q-p)H-qC\}.
\]
In particular $q>p$, which is (C.3).

\paragraph{Coordinates for the remaining sites.} Change to the affine coordinates
$d=(0,0)$, $f=(1,0)$, $e=(1,1)$. Now $\overrightarrow{ef}=(0,-1)$, so every marked chord after $ef$ points right in these coordinates. The slope order on these chords is preserved by their direction determinants. Write $s_{eg}=-\beta<0$ and $s_{fg}=t>1$. Intersecting the lines gives
\[
 g=\left(1+\frac1{t+\beta},\frac{t}{t+\beta}\right),\qquad 0<\beta<t-1.
\]
The last bound follows from (C.3), which here says $2y_g>x_g$. Translate $g$ to the origin and multiply both coordinates by $t+\beta$. Now
\[
 e=(-1,\beta),\quad f=(-1,-t),\quad d=(-1-t-\beta,-t),\qquad
 s_{dg}=\frac{t}{1+t+\beta}>\frac12 .
\]

\subsection*{Crossing conditions involving the right-hand sites}
Suppose $D(eg,df,jm)>0$. Put $w=s_{gj}$, $\mu=s_{em}$, $q=s_{gk}$, and $r=s_{gm}$. By (C.1),
\[
 \tfrac12<w<s_{ek}<1<\mu<q<t<r .
\]
Divide both coordinates by $\mu+\beta$. The line $em$ becomes $y=1+\mu x$. Write
\[
 j=(J,wJ),\quad k=(K,qK),\quad m=(M,rM),\quad Q=em\cap gk=(R,qR).
\]
The marked chords $gj,jk,kl,lm$ give $0<J<K<x_l<M$. Since $s_{ek}<1$ and $r>q>\mu$,
\[
 M=\frac1{r-\mu}<R=\frac1{q-\mu},\qquad
 K<\frac{1+\beta}{(\mu+\beta)(q-1)}.
\]
Let $A=eg\cap df=(t/[\beta(\mu+\beta)],-t/(\mu+\beta))$. For three increasing slopes, $D(E,F,G)>0$ means that $E\cap F$ lies to the left of $F\cap G$. This follows by shearing $F$ horizontal and expanding the three line vectors. Since $j,m$ are above $df$ and $s_{jm}>0$, the assumed positive determinant gives $A_x<J$ and $j$ strictly below $Am$.

At $x_n$, the point $n$ lies above $em,jl$ and below $gk$ by $em<mn$, $jl<ln$, and $kn<gk$. Thus $x_n>R$ and $jl(R)<qR$ since $s_{jl}>q$. Consequently $s_{km}<s_{jl}<s_{jQ}$. Also $s_{kl}>w$, so $l$ lies above the parallel of slope $w$ through $k$ and on $jl$, strictly below $jQ$ there. As $s_{jQ}>s_{km}>w$, the same strict separation holds at $M>x_l$. The difference of the two line heights at $M$ is
\[
 \frac{(q-w)R}{R-J}\left(M-J-K+\frac{JK}{R}\right).
\]
We have therefore obtained three necessary conditions
\[
  j\text{ below }Am,\qquad s_{km}<s_{jQ},\qquad M>J+K-JK/R.       \tag{C.4}
\]

\paragraph{Three relaxations.} First lower $j$ to $(J,J/2)$. This improves both the condition on the line through $A,m$ and the upper bound $s_{jQ}$, and preserves the last inequality. Next increase $\beta$ to $t-1$ with the other parameters fixed. The bound on $K$ increases because $\mu>1$. Point $A$ moves left and up, so the height of $Am$ at $J$ increases. Indeed that height is $y_m-(y_m-A_y)(M-J)/(M-A_x)$. Finally increase $q$ to $1+t/[(\mu+t-1)K]$ to attain the bound on $K$. This value is below $t$ since $K>J>A_x=t/[(t-1)(\mu+t-1)]$. Thus $R$ falls but stays above $M$. The slope $s_{km}$ falls and $s_{jQ}=q+(q-1/2)J/(R-J)$ increases. The last inequality of (C.4) is relaxed. All three strict conditions are preserved. These operations act on the necessary inequalities.

\subsection*{Reduction to three real parameters}
Divide both coordinates by the current $A_x$ and replace each new ordinate $y$ by $(y-x)/(t-1)$. Reuse the letters for the resulting abscissae. Set
\[
 \gamma=\frac{t-1}{t},\qquad b_0=\frac{1-\gamma}{2\gamma},\qquad
 d_0=\frac1\gamma,\qquad u=\frac{\mu-1}{t-1}.
\]
Now $0<\gamma<1$, $1<J<K<M<R$, and direct substitution gives
\[
 A=(1,-d_0),\quad j=(J,-b_0J),\quad k=(K,1),\quad m=(M,Y),\quad Q=(R,R/K).
\]
Both $m$ and $Q$ lie on $y=1+u(x+\gamma)$ and $Y=1+u(M+\gamma)>M$ since $r>t$. In these coordinates (C.4) has the same form.

Put $\rho=KM/R$. The equation at $Q$ and the condition $Y>M$ give
\[
 u=\frac{M-\rho}{KM+\gamma\rho},\qquad
 (K-1)(M-1)<(1+\gamma)(1-\rho).
\]
In particular $0<\rho<1$. Decrease $K$ to $J$ holding $J,M,\rho,\gamma$ fixed and recomputing $R,u,Y$. Then $R=KM/\rho>M$, and $Y$ increases, which raises $Am$ at $J$. The last condition of (C.4) is $M>J+K-J\rho/M$ and becomes weaker. The two slopes in the second condition of (C.4) are positive and their ratio is
\[
 \frac{s_{jQ}}{s_{km}}=
 \frac{M+b_0J\rho}{(M+\gamma)(M-\rho)}
 (M-K)\left(1+\frac{(\gamma+J)\rho}{KM-J\rho}\right).
\]
Both factors depending on $K$ increase as $K$ decreases. Thus all of (C.4) still holds at $K=J$. This equality is allowed in the relaxed inequalities.

Write $J=K=1+x$ with $x>0$. In what follows $u$ denotes the recomputed value. Put
\[
 \eta=\frac{J}{R}=\frac{1-Ju}{1+\gamma u},\quad
 B=s_{jQ}=\frac{1/J+b_0\eta}{1-\eta},\quad
 U=\frac{1+\gamma u}{1-u},\quad L=J(2-\eta).
\]
Here $0<u<1/J$ and $B>1/J>u$. The height and last condition in (C.4) give $L<M<U$. Define
\[
 C(z)=x\{1+u(z+\gamma)+d_0\}-(z-1)(d_0-b_0J),\qquad
 T(z)=(z-J)B-u(z+\gamma).
\]
The other two conditions in (C.4) give $C(M)>0$ and $T(M)>0$. Since $C$ is affine, $C(C.1)>0$, and $1<L<M$, we have $C(L)>0$. Since $T$ is increasing, we have $T(U)>0$. It follows that
\[
                         U-L>0,\qquad T(U)>0,\qquad C(L)>0.     \tag{C.5}
\]

\subsection*{The scalar contradiction}
Write $J=1+x$ as above. The first inequality in (C.5), multiplied by $(1-u)(1+\gamma u)>0$, says
\[
 P(u)>0,\qquad P(v)=(\gamma+J)^2v^2-x(2\gamma+J)v-x.
\]
The polynomial $P$ is convex, $P(0)=-x<0$, and $0<u<1/J$. Thus $P(1/J)>0$. Direct evaluation gives
\[
 P(1/J)=\frac{(\gamma+J)(1+\gamma-x-2x^2)}{J^2},\qquad
             2x^2+x<1+\gamma<2.                                \tag{C.6}
\]
In particular $0<x<1$. Next multiply $T(U)$ by $2\gamma u(1-u)J(\gamma+J)$ and $C(L)$ by $2\gamma(1+\gamma u)$. Both multipliers are positive. Their sum after multiplication simplifies to
\[
 uJ(\gamma+J)\{2x(1-\gamma)-uA_0\},\qquad
 A_0=1+\gamma+(1-3\gamma)x=(1-x)(1+\gamma)+2x(1-\gamma)>0.
\]
Hence $0<u<v_0=2x(1-\gamma)/A_0$. At this second endpoint,
\[
 \begin{aligned}
  P(v_0)&=-\frac{x(1+\gamma)}{A_0^2}\,E(\gamma),\\
  E(z)&=-4xz^3+4x^2z^2+(2x^3+x^2+1)z+1-3x^2-2x^3 .
 \end{aligned}                                                   \tag{C.7}
\]
We claim $E(\gamma)\ge0$ throughout (C.6). Its derivative is
\[
 E'(z)=-12xz^2+8x^2z+(2x^3+x^2+1).
\]
Its two real roots have opposite signs. Thus $E$ first increases and then decreases on the nonnegative axis. Its minimum on $[\max(0,2x^2+x-1),1]$ occurs at an endpoint. At the right endpoint $E(C.1)=2(1-x)^2>0$. For the left endpoint the factorizations are
\[
 \begin{aligned}
 E(0)&=(1+x)^2(1-2x) && (x\le\tfrac12),\\
 E(2x^2+x-1)&=x(1+x)^2(2x-1)^2(5-8x^2) && (x>\tfrac12).
 \end{aligned}
\]
Both are nonnegative, since (C.6) gives $x<(\sqrt{17}-1)/4<\sqrt{5/8}$. Thus $P(v_0)\le0$. Convexity between $0$ and $v_0$ gives $P(u)<0$, contradicting (C.5).

This excludes the positive determinant. Equality would put $A=eg\cap df$ on $jm$. We have $m\notin df$ because $g$ is above $df$ and $s_{gm}>s_{df}$. Thus $A\ne m$. A small displacement of $j$ changes the line $jm$ to either side of $A$, while preserving every strict comparison in (C.1) and the abscissa order. One such perturbation would give the excluded positive determinant. This proves (C.2). \hfill\(\square\)

\section*{Computational material}
The companion archive \emph{Straight lines and pseudolines at levels four through twelve, verification material} contains the coordinate lists, integer potentials, forbidden words, bracket certificates, source code, and reproduction commands. The archive is available from the author as \nolinkurl{Straight_Lines_and_Pseudolines_Certificates.zip}. The finite graph and coordinate checks use exact integers. For the separate full-direction progression, the earlier cost-at-most-nine extraction is supplied with its global scan transcript and regeneration commands. The progression checks operate on that extracted graph. For comparison, a second check of the three relaxed conditions (C.5) uses rational polynomial projection and tests 523 admissible open sectors. The inequalities are strict, so any feasible parameters would include a nonempty open set. The analytic argument in Appendix~\ref{app:12} proves the contradiction directly.

The SHA-256 checksum of the distributed archive is\par\smallskip
{\noindent\small\texttt{ee53fbbf4c9d86a6818bf63a7819c2178dcdf105b0d690614077c83525216d53}\par}
\paragraph{AI assistance.}
OpenAI's ChatGPT and Codex assisted in the computational searches, the construction and checking of certificates, and preparation of the manuscript.

\end{document}